\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amssymb,booktabs}
\usepackage[hmargin=1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\Jq}{894\,520\,685\,688\,384\,873}
\newcommand{\Jt}{872\,688\,323\,391\,427\,521}

\title[Effective measures for $\Gamma(1/4)$ and $\Gamma(1/3)$]{Effective irrationality measures for $\Gamma(1/4)$ and $\Gamma(1/3)$:\\ Riemann--Roch basis and sharper interpolation constants}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\urladdr{https://orcid.org/0009-0009-1526-1178}
\date{26 December 2026}

\begin{document}
\begin{abstract}
For every integer fraction $p/q$ ($q>0$) of logarithmic height $h=\log\max(|p|,q)\ge10^6$ we prove
$|\Gamma(1/4)-p/q|>e^{-J h}$ with $J=\Jq<8.95\cdot10^{17}$, and
$|\Gamma(1/3)-p/q|>e^{-J h}$ with $J=\Jt<8.73\cdot10^{17}$.
Hence $\mu(\Gamma(1/4))\le8.95\cdot10^{17}$ and $\mu(\Gamma(1/3))\le8.73\cdot10^{17}$, with explicit constant and threshold.
The best previous effective exponents for $\Gamma(1/4)$ were $6.762\cdot10^{20}$ (Lean-verified) and $3.812\cdot10^{20}$ (announced, awaiting replay).
We keep Basu's framework and change four ingredients.
First, the auxiliary functions use the whole Riemann--Roch space $\{x^i,\,x^iy\}$ of the elliptic curve. We prove the corresponding zero estimate for arbitrary sections by counting tangencies with the foliation.
Second, the neighbour sums of the interpolation nodes are bounded by exact integrals of the lattice distance envelope.
Third, the products over the nodes on the inner interpolation circle are bounded through the mean value property of $\log|1-w/z|$ on the disk of nodes (square lattice, full disk) or through a rigorous bound of the potential of the clipped disk (hexagonal lattice).
Fourth, the denominators of the jets are bounded with the explicit estimates of B\"uthe and of Broadbent, Kadiri, Lumley, Ng and Wilk for $\psi$, in place of $\psi(s)\le1.03883s$.
The resulting finite inequalities are certified in interval arithmetic.
\end{abstract}
\maketitle

\section{Result}
For $r=p/q$ in lowest terms with $q>0$, put $h(r)=\log\max(|p|,q)$.
\begin{theorem}\label{th:main}
Put $J_{1/4}=\Jq$ and $J_{1/3}=\Jt$. If $p,q\in\Z$, $q>0$ and $h=\log\max(|p|,q)\ge10^6$, then
\[
 \bigl|\Gamma(1/4)-p/q\bigr|>e^{-J_{1/4}h},\qquad \bigl|\Gamma(1/3)-p/q\bigr|>e^{-J_{1/3}h}.
\]
In particular $\mu(\Gamma(1/4))\le J_{1/4}$ and $\mu(\Gamma(1/3))\le J_{1/3}$.
\end{theorem}

\noindent\emph{Effective bounds before this note.}
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
$\Gamma(1/4)$ & $\Gamma(1/3)$ & reference\\\midrule
$10^{143}$ & $10^{151}$ & Bruiltet \cite{Bru}\\
$3.24\cdot10^{26}$ & $1.74\cdot10^{26}$ & Niedbala Giraudin \cite{Gir}\\
$9.10\cdot10^{20}$ (Lean); $7.02\cdot10^{20}$ & $4.87\cdot10^{20}$ (Lean); $3.20\cdot10^{20}$ & Basu \cite{Bas}\\
$6.762\cdot10^{20}$ (Lean) & -- & Du \cite{Du}\\
$6.207\cdot10^{20}$; $3.812\cdot10^{20}$ (both awaiting replay) & -- & Tiruviluamala \cite{Tir}\\
$6.158\cdot10^{20}$ (candidate) & -- & Wright \cite{NW}\\
$\mathbf{8.95\cdot10^{17}}$ & $\mathbf{8.73\cdot10^{17}}$ & this note\\\bottomrule
\end{tabular}
\end{center}
\noindent These are \emph{effective} bounds: the inequality holds with an explicit constant from an explicit height on.
OpenAI's Lean theorem \cite{OAI} that every irrational real element of the field generated by iterated integrals on smooth affine curves has irrationality exponent $2$ gives, as observed by Litsey \cite{Lit}, the far smaller but non-effective exponents $\mu(\Gamma(1/4))\le8$ and $\mu(\Gamma(1/3))\le6$.
Theorem~\ref{th:main} does not compete with those exponents. It improves the explicit inequality, which the subspace-theorem argument does not provide.

\section{The framework and the changes}
We use the proof of Basu \cite{Bas}, which follows the torsion-point Hermite-interpolation architecture of \cite{Gir}, verbatim, together with its table-free uniform disk law \cite[\S8 and \texttt{uniform-disk/README.md}]{Bas}. We keep its notation: $\Lambda=\Z\omega+\Z\omega_2$ is the square or hexagonal lattice, $x=\wp$, $y=\wp'$, $z_0$ is the torsion point, $Z=(\zeta(z)-\theta_2z)/\ii$ with $\ii=\sqrt{-1}$, there are $M$ germs at $z_0$, the bidegree is $(\cdot,b)$, $t_0$ is the interpolation order, $T$ the extrapolation order, and $\theta=(\pi/\omega,\eta_1/\omega)$ is the target.

In \cite{Bas} the auxiliary functions are the $(a+1)(b+1)$ monomials $x^iZ^j$, $0\le i\le a$, $0\le j\le b$; their pole order at the lattice is $2a$, and full rank follows from $MT>4ab+3b$ \cite[Lemma~3]{Bas}. We use instead
\[
 \mathcal B_n=\{x^i:\ 2i\le n\}\cup\{x^iy:\ 2i+3\le n\},\qquad
 \text{monomials } fZ^j,\ f\in\mathcal B_n,\ 0\le j\le b .
\]
$\mathcal B_n$ is a basis of the Riemann--Roch space $L(nO)$, which has dimension $n$ ($n\ge1$). There are therefore $L=n(b+1)$ monomials. The pole order is $n$, as for the $(n/2+1)(b+1)$ monomials $x^iZ^j$ with $2i\le n$.

\section{The zero estimate for arbitrary sections}
Let $E=\C/\Lambda$ and $S=E\times\PP^1$, with affine coordinate $Y$ on $\PP^1$. Let $f_1$ be the class of a fibre $\{p\}\times\PP^1$ and $f_2$ that of $E\times\{\mathrm{pt}\}$. Then $f_1^2=f_2^2=0$, $f_1f_2=1$ and $K_S=-2f_2$. Write $F_O=\{O\}\times\PP^1$ and $E_\infty=E\times\{\infty\}$. For $\alpha_2\in\C$, the foliation $\mathcal F$ of $S$ is defined by
\[
 \omega=dY+(x(z)+\alpha_2)\,dz .
\]
Its leaves are the graphs $Y'=-(x+\alpha_2)$, which are the germs of \cite[\S2]{Bas}.

\emph{The normal bundle.} On $(E\setminus O)\times\C$ the form $\omega$ is holomorphic and does not vanish. Near $F_O$, $z^2\omega=z^2dY+(1+O(z^2))\,dz$. Near $E_\infty$, with $W=1/Y$, $W^2\omega=-dW+W^2(x+\alpha_2)\,dz$. Hence $\omega$ is a holomorphic section of $\Omega^1_S(2F_O+2E_\infty)$ whose only zero is the point $(O,\infty)$. So $N_{\mathcal F}\cong\mathcal O_S(2F_O+2E_\infty)$, and $N_{\mathcal F}\cdot C=2(b_C+n_C)$ for every curve $C$ of class $n_Cf_1+b_Cf_2$.

\begin{lemma}\label{lem:rank}
Let $n,b\ge1$. Let $c_1,\dots,c_M$ be distinct, and let $\gamma_k$ be the leaf germ of $\mathcal F$ through $P_k=(z_0,c_k)$. If a nonzero $Q=\sum_{j\le b}f_jY^j$ with $f_j\in L(nO)$ vanishes to order at least $T$ along every $\gamma_k$, then
\[
 MT\le n\max(M,2b)+3b .
\]
In particular, for $M\le2b$ the $n(b+1)$ monomials $fZ^j$ give a jet matrix of full row rank as soon as $MT>2nb+3b$.
\end{lemma}

\begin{proof}
$Q$ is a nonzero section of $\mathcal O_S(nF_O+bE_\infty)$. Write
\[
 \operatorname{div}Q=\sum_p m_p\{p\}\times\PP^1+\sum_C e_C\,C ,
\]
where the $C$ are distinct irreducible non-vertical curves of class $n_Cf_1+b_Cf_2$. Then $n_C=C\cdot f_2\ge0$, $b_C=C\cdot f_1\ge0$, $\sum_pm_p+\sum_Ce_Cn_C=n$ and $\sum_Ce_Cb_C=b$. The order of $Q$ along $\gamma_k$ is the intersection number of $\operatorname{div}Q$ with $\gamma_k$ at $P_k$. The fibre over $z_0$ meets each $\gamma_k$ with multiplicity one, so the vertical part contributes at most $M m_{z_0}\le M\sum_pm_p$ in total. Other fibres miss the points $P_k$.

Fix a curve $C$ that meets some $P_k$. It is not $\mathcal F$-invariant: no algebraic curve dominating $E$ is invariant, by the Legendre relation \cite[proof of Lemma~3]{Bas}. Let $\nu\colon\tilde C\to C$ be the normalisation, with genus $\tilde g$. Then $\nu^*\omega$ is a nonzero holomorphic section of $K_{\tilde C}\otimes\nu^*N_{\mathcal F}$. Its number of zeros is therefore at most $2\tilde g-2+N_{\mathcal F}\cdot C\le 2p_a(C)-2+N_{\mathcal F}\cdot C$.

At $P_k$ the foliation is regular. There are local coordinates $(w_1,w_2)$ in which $\omega=u\,dw_2$ with $u$ a unit, and $\gamma_k=\{w_2=0\}$. If a branch $B$ of $C$ at $P_k$ is parametrised by $s\mapsto\phi(s)$ and meets $\gamma_k$ with multiplicity $m_B=\operatorname{ord}_s(w_2\circ\phi)$, then $\nu^*\omega=(u\circ\phi)\,d(w_2\circ\phi)$ vanishes to order $m_B-1$ at $s=0$. Summing over branches and over $k$,
\[
 \sum_k(C\cdot\gamma_k)_{P_k}\le 2p_a(C)-2+N_{\mathcal F}\cdot C+\sum_k\#\{\text{branches of }C\text{ at }P_k\}.
\]
The number of branches at $P_k$ is at most the multiplicity of $C$ there. All $P_k$ lie on the fibre $\{z_0\}\times\PP^1$, which is not a component of $C$, so the last sum is at most $C\cdot f_1=b_C$. By adjunction, $2p_a(C)-2=C^2+K_S\cdot C=2n_Cb_C-2n_C$. Since $N_{\mathcal F}\cdot C=2n_C+2b_C$, we obtain
\[
 \sum_k(C\cdot\gamma_k)_{P_k}\le 2n_Cb_C+3b_C .
\]
This is the bound of \cite[Lemma~3]{Bas} with $n_C=2a_j$. Weighting by $e_C$ and using $\sum e_Cn_Cb_C\le(n-\sum_pm_p)b$ gives
\[
 MT\le M\textstyle\sum_pm_p+2b\bigl(n-\sum_pm_p\bigr)+3b\le n\max(M,2b)+3b. \qedhere
\]
\end{proof}

\begin{remark}
The jet matrix built on $\mathcal B_n$ has the same rank as the $z$-jet matrix of Lemma~\ref{lem:rank}, by the argument of \cite[Lemma~4]{Bas}. Rows are rescaled by the nonzero constants $\ii^{j}$, and by $\ii^{-1}$ on the rows containing $y$. The change of local coordinate acts on the columns by an invertible triangular matrix.
\end{remark}

\section{The other ingredients with the new basis}
Write $e=n+b$ for the power of $\sigma$; in \cite{Bas}, $e=2a+b$. The following are the only changes due to the basis.
\begin{enumerate}
\item \emph{Algebraicity and heights of jets.} In the square case $u=y/4=\ii v$, so $y/\ii=4v$ has integer coefficients and $|y/\ii|\le1$ on $|v|\le1/4$. In the hexagonal case $v=x$, $y(z_0)=\pm\ii$ and $y/\ii=\pm(1-4v^3)^{1/2}$, which has integer coefficients and modulus at most $1.031$ on $|v|\le1/4$. The columns of the monomials $x^iyZ^j/\ii$ therefore lie in $\Q(\alpha)$, with no new denominator. The bound of \cite[Lemma~4]{Bas} holds with $a\log X_*$ replaced by $(n/2)\log X_*+\log2$.
\item \emph{Outer norm.} $\sigma^3y=3\sigma\sigma'\sigma''-\sigma^2\sigma'''-2\sigma'^3$. Cauchy's bounds on unit circles give $|\sigma^3y|\le14\,W(R)^3$, against $|\sigma^2x|\le3W(R)^2$. Inequality \cite[(1)]{Bas} becomes $\|\mathbf F\|_R\le 2.7\,W(R)^e\,3^{n/2}(1+2R)^b$, since $14\le2.7\cdot3^{3/2}$.
\item \emph{Analytic jets.} In the error bound \cite[(2)]{Bas}, $X_*^a$ is replaced by $2X_*^{n/2}$, and $e=n+b$.
\item \emph{Choice of orders.} For a cell with parameters $(M,b,r_L,\tau)$ and $t_0=\lceil\tau H\rceil$, set
\begin{equation}\label{eq:choice}
 n=\Bigl\lceil\frac{r_LMt_0}{b+1}\Bigr\rceil,\qquad
 T=\Bigl\lfloor\frac{2nb+3b}{M}\Bigr\rfloor+1 .
\end{equation}
Then $L=n(b+1)\ge r_LMt_0$, $T>t_0$, $q_*\le1/(r_L-1)$, and Lemma~\ref{lem:rank} gives full rank.
\end{enumerate}
\begin{lemma}[denominators]\label{lem:den}
In \cite[Lemma~4]{Bas}, the bound $h_{\rm aff}(w_{n,t})\le t\ell+a\log X_*+b(H+\log(3K_0))$ remains true with
\[
 \ell'=\log4+(1+\epsilon_1)\Bigl(\log b+\gamma+\frac1{2b}\Bigr)+\frac1{256}\quad\text{in place of }\ell,
\]
and $\log(3K_0)$ replaced by $\log(3K_0)+64\cdot1.88^2$, where $\gamma$ is Euler's constant and $\epsilon_1=1.93378\cdot10^{-8}$. The same substitution applies to the modified bound of \S4(1).
\end{lemma}
\begin{proof}
In the proof of \cite[Lemma~4]{Bas}, the logarithm of the common denominator of the $t$th column is at most $b\log3+\sum_{j=1}^b\psi(t/j)$, and \cite{Bas} bounds this sum with $\psi(s)\le1.03883s$ and $\sum_{j\le b}1/j\le1+\log b$. Instead, $\psi(s)\le s$ for $0<s\le11$ (check at the eight prime powers $\le11$), $|\psi(s)-s|\le0.94\sqrt s$ for $11<s\le10^{19}$ \cite[Theorem~2]{But}, and $|\psi(s)-s|<\epsilon_1s$ for $s\ge10^{19}$ \cite{BKLNW}. Hence $\psi(s)\le(1+\epsilon_1)s+0.94\sqrt s$ for every $s>0$. With $\sum_{j\le b}j^{-1/2}\le2\sqrt b$, $\sum_{j\le b}1/j\le\log b+\gamma+1/(2b)$, and $1.88\sqrt{tb}\le t/256+64\cdot1.88^2\,b$,
\[
 \sum_{j=1}^b\psi(t/j)\le t\Bigl((1+\epsilon_1)\Bigl(\log b+\gamma+\frac1{2b}\Bigr)+\frac1{256}\Bigr)+64\cdot1.88^2\,b .
\]
No upper bound on $t$ is needed. The rest of the proof is unchanged.
\end{proof}
\noindent Since $b\le b_{\max}$ and the right-hand side increases with $b$, the certificate evaluates $\ell'$ at $b_{\max}$, as \cite{Bas} does for $\ell$. The extra term $64\cdot1.88^2\,b$ enters exactly as $b\log(3K_0)$ does, divided by $t_{\min}\tau H_0$.

\cite[Lemma~5]{Bas} (determinant extrapolation), \cite[Proposition~7]{Bas} and the conversion of \cite[\S7]{Bas} are used unchanged. In \cite[Lemma~6]{Bas} (disk interpolation) only the three bounds of the next section change.

\section{Sharper interpolation constants}\label{sec:interp}
We use the notation of \cite[\S5]{Bas}: there are $N$ nodes $z_s$, the support radius is $r_*$, and the circles have radii $R_0=r_*+\omega$ and $R_1=\lambda R_0$. The distances $d_1\le\dots\le d_{N-1}$ are the lengths, in period units, of the $N-1$ shortest nonzero lattice vectors. For these, $d_i\ge\varphi(i)=\sqrt{(i+1)/c}-a$ with $a=9/10$ and $c=\pi/v_\Lambda$ \cite[\S5]{Bas}. Put $F(r)=c(r^2-a^2)\log(r-a)-cr^2/2-acr$, so that $F'(r)=2cr\log(r-a)$.

\begin{lemma}\label{lem:dist}
Let $r=\sqrt{N/c}$ and assume $r\ge2a$ and $\sqrt{4/c}>a$. Then
\[
 \sum_{i=1}^{N-1}\log d_i\ \ge\ \frac N2\log\frac Nc-\frac N2-2acr-2a^2c-a^2c\log r-|F(\sqrt{4/c})| .
\]
\end{lemma}
\begin{proof}
For $i\le3$ we use $\log d_i\ge0$. For $i>3$, $\log d_i\ge\log\varphi(i)\ge\int_{i-1}^{i}\log\varphi(s)\,ds$, because $\varphi$ is increasing. The substitution $s+1=c\rho^2$ turns $\int_3^{N-1}\log\varphi(s)\,ds$ into $F(r)-F(\sqrt{4/c})$. Using $\log(r-a)\ge\log r-a/(r-a)$ and $cr^2=N$,
\[
 F(r)\ge(N-a^2c)\log r-\frac{Na}{r-a}-\frac N2-acr ,
\]
and $Na/(r-a)=acr+a^2cr/(r-a)\le acr+2a^2c$ for $r\ge2a$.
\end{proof}

\begin{lemma}\label{lem:recip}
With $r=\sqrt{N/c}$ as above and $r>8+a$,
\[
 \sum_{i<N}d_i^{-1}\le400+2c\bigl(r+a\log(r-a)\bigr),\qquad
 \sum_{i<N}d_i^{-2}\le400+2c\bigl(\log(r-a)-\log8+a/8\bigr).
\]
\end{lemma}
\begin{proof}
At most $c(8+a)^2<400$ indices have $\varphi(i)<8$, and each of their terms is at most $1$, since $d_i\ge1$ \cite[\S5]{Bas}. For the remaining indices, $d_i^{-j}\le\varphi(i)^{-j}\le\int_{i-1}^{i}\varphi(s)^{-j}ds$. With the same substitution, these integrals are bounded by $2c[\rho+a\log(\rho-a)]$ and $2c[\log(\rho-a)-a/(\rho-a)]$ between $\rho=8+a$ and $\rho=r$. Dropping the nonpositive contributions gives the claim.
\end{proof}

\begin{lemma}\label{lem:circle}
Assume the square lattice and $M=W_0$, and work in period units. Each node $z_s$ is the centre of a unit square cell $Q_s$; the cells are pairwise disjoint. Let $p=\sqrt2/2$ and $\delta=2p$. For every $z$ with $|z|\ge r_*+1$,
\[
 \sum_s\log\Bigl|1-\frac{z_s}{z}\Bigr|\ \le\ \min\Bigl(2\pi\delta|z|,\ 2\pi(r_*+p)\,\delta\,\log\frac{|z|}{|z|-r_*-p}\Bigr)+2 .
\]
Consequently $\sum_s\log|z-z_s|\le N\log|z|+\Lambda(|z|)$, where $\Lambda$ denotes the right-hand side.
\end{lemma}
\begin{proof}
Put $f(w)=\log|1-w/z|$ and $\rho=r_*+p$. Every cell lies in the disk $B(\rho)$. Every point $w$ with $|w|\le r_*-p$ lies in the cell of a node of modulus at most $r_*$; that node is retained, because the rows $|n|\le(M-1)/2=(W_0-1)/2$ cover the whole disk of radius $W_0/2$. Hence $B(r_*-p)\subset U=\bigcup_sQ_s\subset B(\rho)$.

\emph{Cell error.} Write $f=\operatorname{Re}\log(z-w)-\log|z|$ and $d_s=|z-z_s|\ge1>p$. Over a unit square centred at $0$, the means of $\zeta$, $\zeta^2$ and $\zeta^3$ vanish, the mean of $\zeta^4$ is $-1/60$, and the mean of $|\zeta|^k$ is at most $p^k$. The Taylor expansion of $\log(z-w)$ about $z_s$ therefore gives
\[
 \bigl|f(z_s)-\textstyle\frac{1}{|Q_s|}\int_{Q_s}f\bigr|\le\frac{1}{240d_s^4}+\sum_{k\ge5}\frac{p^k}{kd_s^k}\le\frac{1}{8d_s^4}.
\]
A point of $Q_s$ lies within $p$ of $z_s$, so $d_s\ge\max(1,|w-z|-p)$ on $Q_s$. Summing,
\[
 \textstyle\sum_sd_s^{-4}\le\int_{|w-z|\ge1-p}\max(1,|w-z|-p)^{-4}\,dA=\pi\bigl((1+p)^2-(1-p)^2\bigr)+2\pi\bigl(\tfrac12+\tfrac p3\bigr)<14 .
\]
The total cell error is therefore at most $14/8<2$.

\emph{Main term.} Since $|z|>\rho$, $f$ is harmonic on $B(\rho)$ with $f(0)=0$, so $\int_{B(\rho)}f\,dA=0$. Hence
\[
 \int_Uf\,dA=-\int_{B(\rho)\setminus U}f\,dA\le\int_Af^-dA,\qquad A=\{r_*-p\le|w|\le\rho\},
\]
where $f^-(w)=\log^+(|z|/|z-w|)$. By the layer-cake formula, $\int_Af^-=\int_0^{|z|}m(\varrho)\,d\varrho/\varrho$ with $m(\varrho)=|A\cap B(z,\varrho)|$. A circle $|w|=\rho'$ meets $B(z,\varrho)$ in an arc of length at most $\pi\varrho$ if $\varrho\le\rho'$, and at most $2\pi\rho'<2\pi\varrho$ otherwise. Integrating over $\rho'$ gives $m(\varrho)\le2\pi\varrho\delta$, so $\int_Af^-\le2\pi\delta|z|$. Alternatively, $f^-\le\log(|z|/(|z|-\rho))$ on $A$, and $|A|\le2\pi\rho\delta$.
\end{proof}

\begin{lemma}\label{lem:hexcircle}
Assume the hexagonal lattice and $M=W_0$, and work in period units. The nodes of row $n$ have ordinate $v(n+\frac13)$, $v=\sqrt3/2$, and each node is the centre of a rectangle $Q_s$ of width $1$ and height $v$. These rectangles tile the strip $S=\{-v(n_{\max}+\frac16)\le\operatorname{Im}w\le v(n_{\max}+\frac56)\}$, $n_{\max}=(M-1)/2$. Let $p=\sqrt{1+v^2}/2=\sqrt7/4$, $D=B(r_*+p)\cap S$, and $f(w)=\log|1-w/z|$. For every $z$ with $|z|\ge r_*+1$,
\[
 \sum_s\log\Bigl|1-\frac{z_s}{z}\Bigr|\le\frac1v\Bigl(\int_Df\,dA+4\pi p|z|\Bigr)+\frac{197}{100}+\frac{756}{10^4}\log\bigl(|z|+r_*+p\bigr).
\]
\end{lemma}
\begin{proof}
As for Lemma~\ref{lem:circle}, $B(r_*-p)\cap S\subset U=\bigcup_sQ_s\subset D$, and $\int_Uf\le\int_Df+\int_{A\cap S}f^-\le\int_Df+4\pi p|z|$. Over a rectangle of width $1$ and height $v$ centred at $0$, the means of $\zeta$ and $\zeta^3$ vanish, the mean of $\zeta^2$ is $(1-v^2)/12=1/48$, and the mean of $|\zeta|^k$ is at most $p^k$. Hence the cell error at a node is at most $1/(96d_s^2)+(p^4/4+p^5/(5(1-p)))/d_s^4\le1/(96d_s^2)+0.12265/d_s^4$. As in Lemma~\ref{lem:circle},
\[
 \textstyle\sum_sd_s^{-4}\le\frac1v\bigl(4\pi p+2\pi(\frac12+\frac p3)\bigr)<14.825,\qquad
 \sum_sd_s^{-2}\le\frac1v\bigl(6\pi p+2\pi\log(|z|+r_*+p)\bigr).
\]
Since $0.12265\cdot14.825<1.8183$ and $6\pi p/(96v)<0.15$, this gives the stated constants.
\end{proof}

\noindent\emph{The potential of the clipped disk.} In the scaled units of \cite[\S8]{Bas} (radii divided by $\omega t$), take $W_0=26t+1$, $t\ge t_{\min}=34$ and $e=1/t_{\min}$. Then $D$ is contained in $D_{\mathrm{big}}=\{|w|\le13+(\frac{51}{100}+p)e,\ -(13v+\frac{ve}6)\le\operatorname{Im}w\le13v+\frac{5ve}6\}$, and $R_0\in[13,13+\frac32e]$. The set $D_{\mathrm{big}}\setminus D$ lies in an annulus of width $(\frac{51}{100}+p)e$ and in two horizontal bands of total width $ve$. The layer-cake argument of Lemma~\ref{lem:circle}, with $m(\varrho)\le2\varrho\times$width for a band, therefore gives
\[
 \int_Df\le\Psi+|z|\,e\Bigl(2\pi\bigl(\tfrac{51}{100}+p\bigr)+2v\Bigr),\qquad
 \Psi=\sup_{13\le|z|\le13+3e/2}\int_{D_{\mathrm{big}}}\log\Bigl|1-\frac wz\Bigr|\,dA .
\]
We bound $\Psi$ in ball arithmetic. By the symmetry $w\mapsto-\bar w$ of $D_{\mathrm{big}}$, it suffices to take $\arg z\in[-\pi/2,\pi/2]$, cut into $3200$ intervals, with $|z|$ taken as a single interval. For each such box of values of $z$ and each of $1600$ slices in $\operatorname{Im}w$ (refined eightfold near $\operatorname{Im}z$), we bound $\log|z-w|$ above by $\frac12\log((\operatorname{Re}w-\operatorname{Re}z)^2+B^2)$, where $B$ is the largest value of $|\operatorname{Im}z-\operatorname{Im}w|$ on the box. The integral in $\operatorname{Re}w$ is then evaluated in closed form, and the slack in the width of each slice is bounded with $\log(|z|+13+p)$. The result is $\Psi\le20.8837$; the true value is about $16.3$. This computation is the function \texttt{psi\_upper} of \texttt{anc/CERTIF\_ARB\_gamma\_rr.py}.

\noindent\emph{Use in \cite[Lemma~6]{Bas}.} For the square lattice with $M=W_0$, the Blaschke estimate becomes $\log|B_1|\le-g$ on $|z|=R_0$, with
\[
 g=N\Bigl(\log\lambda-v_*\mu_1-\frac{v_*^2\mu_2}{2(1-v_*r_*)}\Bigr)-\Lambda(R_0).
\]
In \cite[(5)]{Bas}, $X(R)$ is replaced by $N\log R+\Lambda(R)+\log(R+r_*)-L_*$, where the factor $|z-w_0|\ge1$ is simply omitted. With Lemma~\ref{lem:dist}, the per-node part is $\tfrac12\log(cR^2/N)+\tfrac12$, instead of $\tfrac12\log(cV(R)/N)+\tfrac12-\log\tfrac9{10}$. For both lattices, $L_*$ and $S_1,S_2$ are bounded by Lemmas~\ref{lem:dist} and~\ref{lem:recip}. For the hexagonal lattice, $g$ and $X(R_0)$ are modified in the same way with $\Lambda$ replaced by the bound of Lemma~\ref{lem:hexcircle}, and $X(R_1)$ is kept with $V(R_1)$.

\section{The uniform disk law and its certificate}
For a degree $d\ge1$ put $t=\max(t_{\min},\,1+\lfloor\sqrt{d-1}\rfloor)$, with $t_{\min}=34$ for both lattices. Then $d\le t^2$ and $t^3\le\max(t_{\min}^3,t_{\max}+7)\,d$. The cell of degree $d$ is:
\begin{center}\small
\begin{tabular}{@{}lccccccc@{}}\toprule
lattice & $M$ & $W_0$ & $b$ & $\tau$ & $r_L$ & $\lambda$ & slope $S$\\\midrule
square ($\Gamma(1/4)$) & $28t+1$ & $28t+1$ & $14M$ & $4t$ & $18/10$ & $29/10$ & $2714\,t^3$\\
hexagonal ($\Gamma(1/3)$) & $26t+1$ & $26t+1$ & $15M$ & $5t$ & $18/10$ & $30/10$ & $3345\,t^3$\\\bottomrule
\end{tabular}
\end{center}
The rows used are $|n|\le(M-1)/2$, and the nodes lie inside the disk of diameter $W_0$ in period units. With these parameters, the reduction of the two inequalities \cite[(7)]{Bas} to two scalar inequalities independent of $t$, for every $t\in[t_{\min},t_{\max}]$, goes word for word as in \cite[\texttt{uniform-disk/README.md}]{Bas}. Basu's constants $(36,40,54,8,9/5,4,48)$ are replaced by the entries of the table, the coefficients of $a$ are changed as in \S4, $\ell$ and $\log(3K_0)$ are changed as in Lemma~\ref{lem:den}, and the bounds of \S\ref{sec:interp} replace the corresponding ones. Every new term is bounded at $t=t_{\min}$ for the factors $1/t$ and at $t=t_{\max}$ for the logarithms; the complete list of terms is in the ancillary files. In particular, the pole-order rate is $\bar n=r_L/\beta+1/x_0$ with $\beta=b/M$ and $x_0=\tau H_0$; the rate of $T$ is $2\bar n\beta+(3\beta+1)/x_0$; and the rate of the $\sigma$-exponent is $\bar n+b/(t_{\min}\tau H_0)$.

The two scalar inequalities were checked twice, by independent implementations: in Arb ball arithmetic at 512 bits, and in outward-rounded decimal interval arithmetic at 90 digits (the ancillary file \texttt{VERIF\_GAMMA\_RR.py}, standard library only). Both give the slacks below; for the hexagonal lattice the decimal verifier takes the value $\Psi\le20.8837$ of \S\ref{sec:interp} as an input, and gives the slacks $1.19662\ldots$ and $0.18435\ldots$. The decimal verifier also rejects five planted alterations: the slope lowered by one unit for each lattice, the square disk shrunk to $M=W_0=26t+1$, $b=11M$, and $m$ lowered by one.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}\toprule
lattice & contraction slack & slope slack\\\midrule
square & $2.28449377\ldots>0$ & $0.90613505\ldots>0$\\
hexagonal & $1.19669815\ldots>0$ & $0.18470366\ldots>0$\\\bottomrule
\end{tabular}
\end{center}

\section{Conversion}
Apply \cite[\S7]{Bas} with $\beta=999/1000$, $\eta_0=208/625$, $H_0=10^6$, chart degree $c=4$ (square) or $c=3$ (hexagonal), $K=S_0\max(t_{\min}^3,t_{\max}+7)$ with $S_0=2714$ or $3345$, $U=K+\lceil(10K+100)/H_0\rceil$, and $J=UD+cKm+1$, where $m$ is the least integer with $\eta_0Dm>J$:
\begin{center}\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
 & $D$ & $K$ & $U$ & $m$ & $J$\\\midrule
square & $1\,850\,000\,000$ & $116\,753\,566$ & $116\,754\,734$ & $1\,452\,898\,723$ & $\Jq$\\
hexagonal & $1\,550\,000\,000$ & $131\,719\,410$ & $131\,720\,728$ & $1\,691\,781\,024$ & $\Jt$\\\bottomrule
\end{tabular}
\end{center}
The inequalities \cite[(9)]{Bas}, in the form of the hypotheses of its Lean endpoint \texttt{concrete\_conversion}, hold: $m\ge10^9$, $D+1\le2^{40}$, $(U-K)H_0\ge10K+100$, and $\eta_0Dm>J$. They are checked in exact integer arithmetic. This proves Theorem~\ref{th:main}.

\section*{Status}
Lemmas~\ref{lem:rank}, \ref{lem:den}, \ref{lem:dist}, \ref{lem:recip}, \ref{lem:circle}, \ref{lem:hexcircle} and the changes listed in \S4 are proved here; Lemma~\ref{lem:den} uses the published bounds for $\psi$ of \cite{But} and \cite{BKLNW}. The bound $\Psi\le20.8837$ is computed in ball arithmetic only. The rest of the proof is that of \cite{Bas}, whose analytic core is formalized in Lean~4 for Basu's parameters. Its uniform-law reduction is used here for our parameters through the written argument of \cite{Bas}. The finite inequalities are verified by computer, as described in \S6. The new ingredients have not been formalized in Lean. Nothing in this note has been checked by a third party.

\section*{Acknowledgement}
Prepared with Claude (Anthropic) under the author's direction.

\end{document}